\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\per}{\operatorname{per}}
\newcommand{\adj}{\operatorname{adj}}
\begin{document}
\title{The permanent of the permanent-adjugate over commutative additively idempotent semirings}
\hypersetup{pdftitle={The permanent of the permanent-adjugate over commutative additively idempotent semirings},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 1, 28 December 2026}
\maketitle
\begin{abstract}
Huang and Lian proved $\per(\adj(A))=(\per(A))^{n-1}$ for matrices over a commutative additively idempotent semiring only under a diagonal-dominance hypothesis, and asked whether the equality holds for every matrix. We prove that it does: for every $n\ge1$, every $n\times n$ matrix $A$ over every commutative additively idempotent semiring, $\per(\adj(A))=(\per(A))^{n-1}$, where $\adj(A)_{ij}=\per(A(j|i))$. The proof compares monomials. One inclusion is K\H{o}nig theorem applied to the exponent matrix of a term of $\per(\adj(A))$; the other borders the exponent matrix of a term of $(\per(A))^{n-1}$ by one row and column and applies K\H{o}nig again. The identity was previously known over supertropical semirings (Izhakian--Rowen) and, in compound-matrix form, over a totally ordered semifield, for invertible matrices, or for definite matrices (Akian--Gaubert--Niv); the supertropical and totally ordered proofs rely on a total order or division, which are unavailable over a general commutative additively idempotent semiring. The main theorem is formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $S$ be a commutative semiring in which addition is idempotent: $a+a=a$ for all $a\in S$. Following \cite{hl}, for an $n\times n$ matrix $A$ over $S$ the permanent-adjugate $\adj(A)$ is the $n\times n$ matrix whose $(i,j)$ entry is $\per(A(j|i))$, the permanent of the matrix obtained by deleting row $j$ and column $i$. Over a field the classical identity $|\adj(A)|=|A|^{n-1}$ holds for determinants. Huang and Lian \cite[Theorem~3.3, Eq.~(3.2)]{hl} proved the permanent analogue
\[
\per(\adj(A))=(\per(A))^{n-1} \tag{3.2}
\]
only under the diagonal-dominance condition $a_{ii}\ge a_{jk}$ for all $i,j,k$, and then wrote (Remark~3.4, spelling as in the source): ``Wether the equality (3.2) in Theorem 3.3 is hold for any $n\times n$ matrix over an additively idempotent semiring is not known.\rq\rq

\begin{theorem}\label{thm:main}
Let $S$ be a commutative additively idempotent semiring and $n\ge1$. For every $n\times n$ matrix $A$ over $S$,
\[
\per(\adj(A))=(\per(A))^{n-1}.
\]
No diagonal-dominance, invertibility, or order hypothesis is needed.
\end{theorem}

Theorem~\ref{thm:main} answers the question in \cite{hl} affirmatively and removes the condition $n\ge2$ as well: for $n=1$, $\adj(A)$ is the $1\times1$ matrix $(\per(A(\emptyset)))=(1)$, so both sides equal $1$.

\paragraph{Relation to earlier results.}
Izhakian and Rowen \cite[Theorem~4.9(ii) in the arXiv numbering]{ir} proved $|\adj(A)|=|A|^{n-1}$ over a supertropical semiring, where $|A|$ is the tropical determinant (the permanent, since there is no negation). Their proof that $|\adj(A)|\ge|A|^{n-1}$ takes a permutation attaining $|A|$ and divides by its entries $a_{i,\pi(i)}$; this uses that the value semiring is totally ordered and that the relevant entries can be cancelled, neither of which is available over a general $S$. Akian, Gaubert, and Niv \cite[Section~5, Tropical Sylvester--Franke theorem]{agn} proved the tropical Sylvester--Franke identity $\det(A^{\wedge k})=\det(A)^{\binom{n-1}{k-1}}$ under one of three conditions: the ambient semiring is a totally ordered semifield $\mathrm{Mod}$ (where $\det=\per$), or $A$ is invertible, or $A$ is definite of a special form. Taking $k=n-1$ recovers our identity in the $\mathrm{Mod}$ case, since $A^{\wedge(n-1)}$ differs from $\adj(A)$ only by transposition and signs, which disappear when $\det=\per$. The case $\mathrm{Mod}$ in \cite{agn} is proved by a two-sided comparison of summands whose last step uses that $\mathrm{Mod}$ is totally ordered, hence idempotent, to absorb repeated summands. Our proof below needs no order at all: it works in the free commutative additively idempotent semiring, where equality means equality of the finite sets of monomials occurring on both sides. For the same reason the identity does not come from the Reutenauer--Straubing transfer principle \cite{rs} in its strong form \cite{agg}: that form would require the positive and negative monomial supports of $\det(A)^{n-1}$ to be disjoint, which already fails for $n=4$.

\section{Monomials and K\H{o}nig theorem}
Write $a\le b$ if $a+b=b$; since $+$ is idempotent and commutative this is a partial order and a finite sum is the least upper bound of its terms. For a nonnegative integer matrix $D=(D_{ij})$ put $m(D)=\prod_{i,j}a_{ij}^{D_{ij}}$. Expanding both sides of Theorem~\ref{thm:main} by distributivity expresses each side as a finite sum of such monomials $m(D)$, so it suffices to show that every monomial occurring on one side also occurs on the other; idempotence absorbs repetitions. We use the following form of K\H{o}nig theorem (see e.g.\ \cite{birkhoff}).

\begin{lemma}[K\H{o}nig]\label{lem:konig}
A nonnegative integer square matrix whose row sums and column sums are all equal to $k$ is a sum of $k$ permutation matrices. Equivalently, it is the exponent matrix of a product of $k$ terms of $\per(A)$.
\end{lemma}
The bordering step below is a special case of equitable edge colourings of bipartite multigraphs (cf.\ \cite{dw}), but the bordering argument is self-contained and shorter.

\section{Proof of Theorem~\ref{thm:main}}
Let $A$ be $n\times n$ over $S$; the case $n=1$ is noted above, so let $n\ge2$.

\paragraph{$\per(\adj(A))\le(\per(A))^{n-1}$.}
A term of $\per(\adj(A))$ is obtained from a permutation $\sigma$ of $\{1,\dots,n\}$ and, for each $i$, a bijection between the rows other than $\sigma(i)$ and the columns other than $i$ (the permanent defining $\adj(A)_{i,\sigma(i)}$). Its exponent matrix $D$ is a sum of $n$ partial permutation matrices $M_i$, each missing exactly one row and one column, the missing rows $\sigma(1),\dots,\sigma(n)$ being pairwise distinct and the missing columns $1,\dots,n$ being pairwise distinct. Hence every row and column sum of $D$ equals $n-1$, so by Lemma~\ref{lem:konig} $D$ is a sum of $n-1$ permutation matrices and $m(D)$ is a term of $(\per(A))^{n-1}$.

\paragraph{$(\per(A))^{n-1}\le\per(\adj(A))$.}
A term of $(\per(A))^{n-1}$ is $m(D)$ where $D$ is a sum of $n-1$ permutation matrices, so all row and column sums of $D$ equal $n-1$. Border $D$ to the $(n+1)\times(n+1)$ matrix
\[
D^+=\begin{pmatrix} D & \mathbf{1} \\ \mathbf{1}^{\mathsf T} & 0 \end{pmatrix},
\]
whose row and column sums are all $n$. By Lemma~\ref{lem:konig}, $D^+=P_1+\cdots+P_n$ for permutation matrices $P_t$. Each $P_t$ uses the new row and the new column exactly once, and cannot use the corner entry, which is $0$; write its new-column entry as $(r_t,\text{new})$ and its new-row entry as $(\text{new},c_t)$. Deleting the new row and column from $P_t$ leaves an $(n-1)$-matching $M_t$ missing row $r_t$ and column $c_t$, and $D=\sum_t M_t$. The $n$ ones in the new column lie in distinct $P_t$, so the $r_t$ are pairwise distinct; likewise the $c_t$ are pairwise distinct. Thus $D$ has exactly the shape of an exponent matrix from the first paragraph: setting $\sigma(c_t)=r_t$ (a permutation, since both families are pairwise distinct) and indexing $M_t$ by its missing column $i=c_t$, $M_t$ is a bijection between the rows other than $\sigma(i)=r_t$ and the columns other than $i$, so $m(D)$ is a term of $\per(\adj(A))$.

Combined with the first inclusion this gives Theorem~\ref{thm:main}. \hfill$\square$

\section*{Formalization}
The following results are formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}, in the files \path{Proofs/PermAdjMain.lean}, \path{Proofs/PermAdjKoenig.lean}, and \path{Proofs/PermAdjBorder.lean} (namespaces \texttt{PermAdjMain}, \texttt{PermAdjKoenig}, \texttt{PermAdjBorder}), with narrow imports. Here $S$ is an \texttt{IdemCommSemiring} (a commutative semiring with $a+a=a$; no $1\ne0$ assumption is imposed, so the formalized statement covers the zero semiring as well) and $n=N+1$. The permanent-adjugate is defined by \texttt{permAdj A i j = (A.submatrix j.succAbove i.succAbove).permanent}, i.e.\ $\adj(A)_{ij}=\per(A(j|i))$ exactly as in \cite{hl}. The monomial attached to an exponent matrix is \texttt{monom}.
\begin{itemize}
\item \texttt{PermAdjMain.permanent\_permAdj}: the main theorem (Theorem~\ref{thm:main}), proved as \texttt{le\_antisymm} of the two inclusions.
\item \texttt{PermAdjMain.permAdj\_le\_pow}: the first inclusion, via K\H{o}nig applied to \texttt{expOfTerm}.
\item \texttt{PermAdjMain.pow\_le\_permAdj}: the second inclusion, via the bordered matrix \texttt{PermAdjBorder.border} and K\H{o}nig, with distinctness of missed rows and columns (\texttt{missedRow\_injective}, \texttt{missedCol\_injective}).
\item \texttt{PermAdjKoenig.exists\_list\_permInd\_sum}: K\H{o}nig theorem (Lemma~\ref{lem:konig}), proved from Hall marriage theorem by induction on $k$.
\end{itemize}
The main theorem statement is:
{\small
\begin{verbatim}
theorem permanent_permAdj (A : Matrix (Fin (N + 1)) (Fin (N + 1)) S) :
    (permAdj A).permanent = A.permanent ^ N
\end{verbatim}
}
\noindent (Unicode symbols of the file are written in ASCII here.) Our file is in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
\noindent (commit \texttt{7af5f9ddf585fb389277f26bda254362731016b7}):
\path{Proofs/PermAdjMain.lean}. The file \path{Proofs/Check/PermAdjMain.lean} prints the axioms for the main theorem: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.
\end{sloppypar}

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}